\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Fluctuations of local Gowers moments of signs},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\V}{\mathcal V}
\newcommand{\J}{\mathcal J}
\newcommand{\D}{\mathcal D}
\newcommand{\W}{\mathcal W}
\newcommand{\Q}{\mathcal Q}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\begin{document}
\begin{center}
{\LARGE\bfseries Fluctuations of local Gowers moments of signs\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let independent uniform signs be given on the integers. On a
long interval the main term of a Gowers moment comes from
cubes with a zero increment. We determine the joint fluctuations
of the remaining terms as both endpoints vary. At orders $r\ge2$
the limits are independent Gaussian fields, including for different
products of shifts of the same signs, up to translation of the
shifts. We give exact finite covariances between orders.
The variance of the centred numerator is a quasi-polynomial
whose least period grows doubly exponentially with the order.
For
intervals of length at least $H$ near a point, the maximum and
the $q$-variation of the original moment have the same second
term for $q>2$. Its law is a supremum of a Gaussian field over
intervals of length one. At orders at least three every
maximiser has length $H$ except on an event of probability bounded by a stretched exponential. At order two the excess
is $O_A(\log H)$ with probability $1-O_A(H^{-A})$ for each
$A>0$. For deterministic signs we deduce
corresponding laws from fixed-shift correlations, taking the
sampling range to infinity before $H$. We give a sufficient
condition for a simultaneous limit and a counterexample under
the fixed-shift hypothesis alone.
\end{abstract}

\section{Choosing the interval after seeing the signs}

Let $\xi(n)$ be independent uniform signs on $\Z$. Consider
the two sequences
\[
             \xi(n),\qquad \xi(n)\xi(n+1).
\]
Each is a sequence of independent uniform signs, but the
first determines the second. Suppose we inspect both sequences
on intervals near the origin. On each interval $J$ take the
average of
\[
       a(n)a(n+h)a(n+k)a(n+h+k)
\]
over all integer parallelograms in $J$, including those with
a zero increment. Can the fluctuations for the two sequences
be distinguished from two independent copies? What if we
choose the interval, or an entire nested chain, from the data?

We show that the two limiting fields are independent. With
$|J|\ge H$ and the distance of $J$ from the origin at most
a fixed multiple of its length, the largest average is
$3/H$ to first order. Its fluctuation has size $H^{-3/2}$.
The same random correction occurs for the variation along
the best chain. Both statements extend to higher cubes, with
a different scale of fluctuations at each order. The
centred numerators on two intervals have covariance determined
solely by the length of their intersection. It is an exact
quasi-polynomial in that length even across different orders.
A binary splitting rule yields sharp bounds on the orders
of the roots of unity that occur in it. It also gives
a lower bound on the period by forcing a large family of poles
simultaneously.

\subsection{Cubes and intervals}
For an integer $r\ge1$ put $D_r=r+1$, $m_r=2^r$ and
$\Omega_r=\{0,1\}^r$. Write
\[
 w=(n,h_1,\ldots,h_r),\qquad v_\omega(w)=n+\omega\cdot h,\qquad
 \Q_r(J)=\{w\in\Z^{D_r}:v_\omega(w)\in J\ \forall\omega\in\Omega_r\}.
\]
For a real sequence $a$ and a finite nonempty integer interval
$J$ of length $L$, put
\[
 V_r(a;J)=\frac{1}{p_r(L)}
          \sum_{w\in\Q_r(J)}\prod_{\omega\in\Omega_r} a(v_\omega(w)),
 \qquad
 p_r(L)=|\Q_r(J)|=\sum_{i=0}^r 2^i\binom ri\binom L{i+1}.
\]
This is $\|a\|_{U^r(J)}^{m_r}$, with the origin averaged as
well as the increments. For signs the cubes with a zero
increment contribute exactly their proportion
\begin{equation}\label{d}
 d_r(L)=1-\frac{2^r\binom L{r+1}}{p_r(L)}.
\end{equation}
Define the centred moment and its numerator by
\[
 R_r(a;J)=V_r(a;J)-d_r(L),\qquad U_r(a;J)=p_r(L)R_r(a;J).
\]
We use the same subtraction for sequences extended by zero.
For independent signs it is exact centring, as proved below.
At $r=2$, $p_2(L)=(2L^3+L)/3$ and $d_2(L)=(2L^2-L)/p_2(L)$.

Fix $B\ge2$, $2<q<\infty$. At $x\in\Z$ let $\J_H(x)$ consist
of all finite integer intervals $J$ with
\[
        |J|\ge H,\qquad \dist(x,J)\le B|J|.
\]
For a function $F$ of intervals write
\[
 M(F)=\sup_J|F(J)|,\qquad
 \V_q(F)=\sup_{J_0\subseteq\cdots\subseteq J_k}
     \left(\sum_{i=1}^k|F(J_i)-F(J_{i-1})|^q\right)^{1/q}.
\]
The suprema refer to the indicated family and the chains are
finite. Use zero for an empty supremum. The limiting operations
are on real intervals in
\[
 \D=\{I=[u,v]:v-u\ge1,\ \dist(0,I)\le B(v-u)\}.
\]
The measure of such an interval is its length. When a
maximiser of $V_r$ exists we select one by taking first
the shortest and then the leftmost. Write $\ell_H$ for
its length and $u_H$ for its left endpoint minus $x$,
divided by $H$.

\subsection{Joint laws}
Allow independent uniform signs $\xi_c(n)$ indexed by $n\in\Z$
and a label $c$ in a finite set $\mathcal C$. For each nonempty
finite $A\subset\mathcal C\times\Z$ form
\begin{equation}\label{shifted}
        a_A(n)=\prod_{(c,h)\in A}\xi_c(n+h).
\end{equation}
Two sets $A$ are equivalent if one is obtained by adding a
single integer to all the shifts in the other, leaving the
labels in place. We take one representative per class, with
the least shift zero. Translations are discussed below.

For each pair $(r,A)$ with $r\ge2$ let $\W_{r,A}$ be a real
white noise on $\R^{D_r}$ with Lebesgue control measure.
Take these noises independent, together with independent
real white noises $\W_{1,A}$ on the line. Use the continuous
versions of the following fields on intervals of positive length,
writing $\W(I^d)$ for the value on the indicator of the
Cartesian power.
\begin{align}
 Z_{r,A}(I)&=\sqrt{r!\,(r+1)!}\,
               \frac{\W_{r,A}(I^{D_r})}{|I|^{D_r}}
                        &&(r\ge2),\label{Z}\\
 Z_{1,A}(I)&=\frac{\W_{1,A}(I)^2}{|I|^2}-\frac1{|I|}.
 \label{Z1}
\end{align}
Thus for $r\ge2$ the covariance within one field is
\begin{equation}\label{covlimit}
    r!\,(r+1)!\,
         \frac{|I\cap I'|^{r+1}}{|I|^{r+1}|I'|^{r+1}} .
\end{equation}

\begin{thm}\label{fields}
Let $H$ tend to infinity through positive integers. On the grid
$u=k/H$, $v=l/H$ with $k<l$ integers, put
\[
 X_{r,A,H}(u,v)
       =H^{D_r/2}R_r(a_A;[k,l)\cap\Z).
\]
Interpolate bilinearly in the two endpoints on grid squares
with all corners in $u<v$. On compact subsets of $u<v$
these fields converge jointly in distribution in the uniform
topology to $Z_{r,A}$ for every finite collection of pairs.
On $\J_H(0)$,
\begin{equation}\label{ov}
 H^{D_r/2}\big(M(R_r),\V_q(R_r)\big)
      \ \Longrightarrow\ \big(M(Z_{r,A}),\V_q(Z_{r,A})\big).
\end{equation}
Here and below the argument $a_A$ is implicit on the left,
and the limiting functionals act on $\D$. The convergence
includes all finite positive moments of the functionals.
\end{thm}

The next result concerns the variation of the original
moments. Its second term differs from the variation in
\eqref{ov}. Define the signed supremum
\[
             S_{r,A}=\sup_{I\in\D,\ |I|=1} Z_{r,A}(I).
\]

\begin{thm}\label{raw}
With the same conventions and $r\ge2$,
\begin{equation}\label{raw-e}
 H^{D_r/2}\big(M(V_r)-d_r(H),\V_q(V_r)-d_r(H)\big)
      \ \Longrightarrow\ (S_{r,A},S_{r,A}).
\end{equation}
In particular both $HM(V_r)$ and $H\V_q(V_r)$ tend to
$r(r+1)/2$ in every finite positive mean. At $r=1$ the pair
$H(M(V_1),\V_q(V_1))$ converges in law to the same functionals
of $\W_{1,A}(I)^2/|I|^2$. All these convergences in law hold
jointly with Theorem~\ref{fields} and include convergence of
all finite absolute moments.
\end{thm}

The exact centring in \eqref{raw-e} matters. From $r=3$ onwards
the error in replacing $d_r(H)$ by its first term can be at
least as large as the random correction. The proof uses
$q>2$ to control small changes of the endpoints, and strict
convexity of the variation sum to identify the one large
decrease which gives the second term.

\begin{thm}\label{selector}
Let $r\ge2$. The maximum of $V_r$ on $\J_H(0)$ is attained
almost surely. For every $A_0>0$ the probability is
$1-O_{A_0,r,B}(H^{-A_0})$ that \emph{all} maximisers satisfy
\begin{equation}\label{width}
 \begin{cases}
     |J|-H\le C_{A_0,B}\log(2H) & (r=2),\\
     |J|=H & (r\ge3).
 \end{cases}
\end{equation}
For $r\ge3$ the exceptional probability is at most
$C\exp(-cH^{(r-2)/m_r})$ for some $C,c>0$ depending on $r,B$.
Jointly with Theorems~\ref{fields} and~\ref{raw},
\[
  (\ell_H/H,u_H)\ \Longrightarrow\ (1,\Theta_{r,A}),\qquad
  \Theta_{r,A}=\mathop{\rm arg\,max}_{-B-1\le u\le B}
                      Z_{r,A}([u,u+1]).
\]
The maximising point on the right is almost surely unique.
The expected gain satisfies $\E S_{r,A}\ge\sqrt{r!\,(r+1)!/\pi}$.
\end{thm}

\subsection{Deterministic signs}
Now let $b_c(n)$ be fixed signs for $n\ge1$. Use $b$ in
place of $\xi$ in \eqref{shifted}, with $a_A(n)=0$ for $n\le0$.
Assume that for every finite nonempty set
$F\subset\mathcal C\times\Z_{\ge0}$,
\begin{equation}\label{normal}
        \frac1X\sum_{n=1}^X\prod_{(c,h)\in F} b_c(n+h)
               \longrightarrow0 .
\end{equation}
All the shifts in this condition are fixed. To sample the
sequence, choose $x$ uniformly from $\{1,\ldots,X\}$. In the
interpolated fields translate the integer interval by $x$.
For the functionals use $\J_H(x)$ with upper length cutoff
$CX$, where $C\ge1$ is fixed.

\begin{thm}\label{empirical}
Under \eqref{normal} the conclusions in
Theorems~\ref{fields} and~\ref{raw} hold with the empirical
sampling just described, taking $X\to\infty$ at fixed $H$
and then $H\to\infty$. They also hold in a simultaneous
limit if $H=H(X)\to\infty$, $\log H=o(\log X)$ and
for every fixed integer $k\ge1$ and $D,M,A_0>0$,
\begin{equation}\label{meso}
 \max_{\substack{F\subset\mathcal C\times[0,H^M]\\1\le |F|\le k}}
 \ \max_{0\le Y\le D X}
  \frac1X\left|\sum_{1\le n\le Y}\prod_{(c,h)\in F}b_c(n+h)\right|
                      \ll_{k,D,M,A_0} H^{-A_0},
\end{equation}
where the shifts are integers.

The joint convergence in distribution in Theorem~\ref{selector}
holds in both regimes. In the iterated regime the same
probability estimates hold with a limit superior in $X$
for the exceptional probability at each $H$. In the simultaneous
regime the inverse power estimates hold with $C_{A_0,B}\log(2H)$
replaced by $H^\eps$ for any fixed $\eps>0$, allowing dependence
on $\eps$ and on the data in \eqref{meso}.
\end{thm}

Taking $X\to\infty$ for a fixed finite collection of intervals
is immediate from \eqref{normal}. The difficulty is that at
each $X$ the functionals can use \emph{every} length up to $CX$.
Section~\ref{large} gives the required analytic estimate.
For each system satisfying \eqref{normal} one can always choose
$H$ growing sufficiently slowly to satisfy \eqref{meso}, by
diagonalisation.

\begin{cor}\label{finite}
For a single sign sequence $a$ and fixed $r\ge2$, take an
even integer $p$ with $1/q+2/p<1/2$. Suppose \eqref{normal}
holds for $a$ for even cardinalities at most $pm_r$. For
the above empirical sampling,
\[
 \limsup_{X\to\infty}
 \big\| M(R_r)+\V_q(R_r)+|M(V_r)-d_r(H)|
                   +|\V_q(V_r)-d_r(H)|\big\|_{L^2}
                   \ll_{r,B,q,p} H^{-D_r/2}
\]
as $H\to\infty$.
\end{cor}

There is a genuine restriction on simultaneous limits, even
with the correlations at all fixed orders.

\begin{prop}\label{obstruction}
For every prescribed $H(X)\to\infty$ with $H(X)=o(X)$ there
is a single sequence of signs satisfying \eqref{normal}
for one label such that, along a sequence $X_j\to\infty$,
both $HM(V_r)$ and $H\V_q(V_r)$ diverge to infinity in
probability for every fixed $r\ge2$.
\end{prop}

\subsect{Liouville products}
Let $\lambda(n)=(-1)^{\Omega(n)}$, where $\Omega(n)$ counts
prime factors with multiplicity. For the arithmetic application
assume that every nonempty product of Liouville functions along
pairwise nonproportional integer affine forms with positive slopes
and nonnegative intercepts has ordinary mean zero. This is the
Liouville case with weight one of Vojdanovski
\cite[Theorem 1]{VV}, whose approach uses Dirichlet GRH.
We need only the stated correlations.
Take the three labels to be
\begin{equation}\label{three}
      b_0(n)=\lambda(n),\quad b_1(n)=\lambda(3n+1),\quad
      b_2(n)=\lambda(3n+2).
\end{equation}
The offsets of all shifted forms after division by their slopes
are $h$, $h+1/3$ and $h+2/3$. They are distinct in every product
in \eqref{normal}, so that hypothesis holds. In particular
the three sequences
\begin{equation}\label{liouville}
 \lambda(n),\qquad \lambda(n)\lambda(n+1),\qquad
 \lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2)
\end{equation}
have independent limiting fields at each order. The conclusion
is the iterated limit in Theorem~\ref{empirical}. The cited
argument does not give the quantitative condition \eqref{meso}.

\subsection{Relation to earlier work}
At order two an exact link with binary sequences is useful.
For a sign word $a(0),\ldots,a(L-1)$ put
$P(z)=\sum_{j=0}^{L-1}a(j)z^j$. On the unit circle with
normalised Haar measure,
\begin{equation}\label{little}
 \frac{p_2(L)}{L^2}V_2
       =\frac{\|P\|_4^4}{L^2}
       =1+\frac{2}{L^2}\sum_{h=1}^{L-1}
               \left(\sum_{j=0}^{L-h-1}a(j)a(j+h)\right)^2 .
\end{equation}
The last term after the one is the autocorrelation demerit
factor. Both equalities follow by grouping the quadruples
with equal pair sums according to a difference. Jedwab
\cite[Theorem 1]{Jed} gives the exact mean and variance.
Katz and Ramirez \cite[Theorems 1.3 and 1.4]{KRfirst}
analyse the third and fourth central moments. In
\cite[Theorems 1.5 and 1.6]{KR} they give
quasi-polynomial central moments for the unnormalised
sum of squares and the limiting standardised moments of
every order.

Chen, Fang and Zhang \cite[Theorem 1.1 and the discussion of
$p=4$ following Corollary 1.2]{CFZ} give a functional limit
for the normalised $L^p$ profile of a random Littlewood
polynomial, with the exponent varying and the lengths forming
a family of prefixes. At $p=4$, the covariance of their
centred fluctuations in logarithmic time is
$(16/3)\exp(-3|t-s|/2)$. This agrees with \eqref{covlimit}.
Indeed \eqref{little} changes the scale by a factor $2/3$
after normalising the moment at its own length, and the
intervals $[0,e^t]$ and $[0,e^s]$ are nested.
Here we keep the power defining a cube moment, let both
endpoints vary, and allow several cube orders and several
products of shifts simultaneously. We also take variations
over every nested chain, with no upper scale in the limit.

Limit theorems for homogeneous sums include the universality
theorem of Nourdin, Peccati and Reinert
\cite[Theorem 1.2]{NPR} and the functional de Jong theorem
of D\"obler, Kasprzak and Peccati \cite[Theorem 1.4]{DKP}
for prefix processes. We give a direct moment proof in which
the required small contractions follow from a rank property
of the cube. One issue specific to signs is that different
cubes can define exactly the same random variable. In order
three, increments $(1,1,6)$ and $(2,3,3)$ already give an
example with the same least vertex. We handle these coincidences
first, including an exact finite covariance formula between
different orders.

One ingredient in that formula is a known multiplicity from
the theory of lacunary sums. For signed powers of two the
weight in \eqref{kappa} agrees exactly with the multiplicity
of Aistleitner, Kabluchko and Prochno
\cite[definition preceding Example 5.2 and Lemma 5.6]{AKP}.
Their Lemma 6.5 and the first step of the proof of Theorem C
also exploit separation across a gap. For geometric sequences
see already \cite[Appendix A]{AGKPR}. Here we keep the two
sign counts, the minimum and the common sum of the two lists
as separate parameters. The common sum governs the poles for
our interval statistic. Section~\ref{poles} explains how
binary expansions give non-cancellation at many of these poles.

The estimate used for the deterministic transfer is a
bounded diagonal case of the method for variation of local Gowers
averages in \cite[Theorems 1.5 and 1.6, Corollary 9.2]{Var}.
We include the proof.
The probabilistic limit theorems for independent signs do not
use that estimate.

\section{Which cubes give the same product?}\label{which}

For fixed increments $h_1,\ldots,h_r$, the distance between
the two extreme vertices is $\sum_i|h_i|$. The number of
origins in an interval of length $L$ is therefore
$(L-\sum_i|h_i|)_+$. With $j$ nonzero increments we can
choose their locations and signs in $\binom rj 2^j$ ways.
For positive lengths $g_1,\ldots,g_j$ the sum of
$(L-\sum_i g_i)_+$ is $\binom L{j+1}$, by counting increasing
lists of $j+1$ points by their successive gaps. This proves
the formulas for $p_r$ and $d_r$. In particular
\begin{equation}\label{asym}
 p_r(L)=\frac{2^r}{(r+1)!}L^{r+1}+O_r(L^r),\qquad
 d_r(L)=\frac{r(r+1)}{2L}+O_r(L^{-2}).
\end{equation}
The latter rational function is eventually decreasing, by
differentiation at infinity.

Each sequence in \eqref{shifted} separately has the law of
independent uniform signs. Indeed the product at any nonempty
finite set of positions contains an individual sign occurring
once. Take the smallest position and a label at the least
shift in $A$. Every nonconstant product of distinct coordinates
therefore has mean zero, which determines the uniform law on
every finite word.

\begin{lem}\label{support}
Consider a single independent sign sequence. A cube with a zero
increment has product one. Otherwise, write $b$ for its smallest
vertex and $g_i=|h_i|$. Its product is a nonconstant character
of the signs, with the following properties.
\begin{enumerate}
\item Its support determines $b$ and $b+\sum g_i$.
\item Two cubes give the same character if and only if $b$ agrees
and the two lists of lengths agree up to permutation after
repeated replacement of two equal lengths $d,d$ by $2d$.
\item The number of cubes of order $r$ giving any one nonconstant
character is bounded in terms of $r$ only.
\end{enumerate}
\end{lem}
\begin{proof}
A zero increment pairs the vertices. Otherwise both extreme
vertices are unique. The support, after subtraction of $b$,
is the set of exponents with coefficient one in
\[
                        \prod_i(1+z^{g_i})\in\F_2[z].
\]
The indicated replacement leaves this product unchanged.
Once all lengths are distinct, the least positive exponent
is the least length. Divide by the corresponding binomial
and repeat to recover the list. To return to $r$ lengths
takes at most $r-1$ splittings, each with at most $r$
choices. The orders of the increments and their signs then
give at most $r!2^r$ choices, with the origin determined.
\end{proof}

In particular the expectation of $V_r$ is $d_r$. There is an
equivalent test for equality of reduced lists. For each odd
integer $a\ge1$ add up those lengths with odd part $a$.
The replacements preserve these sums, and their binary expansions
after division by $a$ give the final distinct lengths.

\begin{cor}\label{cross}
For a single sign sequence of the above law and two integer
intervals $J,J'$ with $L=|J\cap J'|$,
\begin{equation}\label{cross-e}
 \E U_r(J)U_s(J')
   =2^{r+s}\sum_{\substack{g\in\N^r,\ h\in\N^s}}
                   \chi(g,h)\left(L-\sum_i g_i\right)_+ ,
\end{equation}
where $\N=\{1,2,\ldots\}$ and $\chi(g,h)$ is the indicator
that the reduced lists agree. In particular
\begin{equation}\label{diag}
   \E U_r(J)U_r(J')=2^r r!\,p_r(L)+O_r((1+L)^r).
\end{equation}
\end{cor}
\begin{proof}
The surviving pairs of products must have the same character.
Both extremes then lie in the intersection. The number of
possible least vertices is the positive part in \eqref{cross-e},
and each orientation gives one admissible origin. For $r=s$,
apart from $O_r((1+L)^r)$ cubes the increments are nonzero and
their absolute values are all distinct. Their reduced lists
already have length $r$, hence each such cube has precisely
$2^r r!$ partners in the intersection. The other nonconstant
characters have bounded multiplicity by Lemma~\ref{support}.
\end{proof}

\section{Exact covariances between orders}\label{exact}
We can calculate \eqref{cross-e} without having to enumerate
all lengths up to $L$. Put
\[
 F_{r,s}(z)=\sum_{g\in\N^r,\ h\in\N^s} \chi(g,h)\,z^{\sum g_i},
 \quad
 \mathcal A(z;u,v)=\sum_{r,s\ge0}F_{r,s}(z)\frac{u^r v^s}{r!\,s!},
 \qquad L_j(z)=\frac{z^j}{1-z^j}.
\]

The empty list agrees only with the empty list. All series
operations are formal.

\begin{thm}\label{exp}
There are integers $C_{r,s,n}$, given by a finite sum below, with
\begin{equation}\label{cumulant}
   \log\mathcal A
     =\sum_{r,s\ge1}\frac{u^r v^s}{r!\,s!}
            \sum_{1\le n\le2^{r+s-2}} C_{r,s,n} L_n(z).
\end{equation}
As a function of $L$, \eqref{cross-e} is a quasi-polynomial
of degree $\min(r,s)+1$ for every $L\ge0$.
Its generating function is $2^{r+s}z F_{r,s}(z)/(1-z)^2$.
For $1\le r\le s$ and $|J|=L$,
\begin{equation}\label{leading}
 \Cov(V_r(J),V_s(J))
      =s!(s+1)!\,[v^s]\Phi(v)^r\,L^{-(s+1)}
                       +O_{r,s}(L^{-s-2}),
\end{equation}
where
\[
 \Phi(v)=\sum_{j\ge1}\frac{v^j}{j!}
   \sum_{\substack{q_1,\ldots,q_j\ge0\\\sum_i2^{-q_i}=1}}
                              2^{-\max_i q_i}.
\]
\end{thm}

For instance the leading coefficients in orders $(2,2),(2,3)$
and $(3,3)$ are respectively $12,72,144$. Hence the correlation
coefficient between orders two and three on the same interval
is $\sqrt{3/L}+O(L^{-3/2})$.

\begin{proof}
Give the $r+s$ slots distinct labels. For a subset $B$ of
the labels let $\chi_B=\chi(g_B,h_B)$ be the indicator for the
two sublists. Put
\begin{equation}\label{kappa}
  \kappa(g,h)=\sum_\pi(-1)^{|\pi|-1}(|\pi|-1)!
                                      \prod_{B\in\pi} \chi_B ,
\end{equation}
where $\pi$ runs over set partitions. In $\log\mathcal A$
the coefficient of $u^rv^s/(r!s!)$ is
$\sum_{g,h}\kappa(g,h)z^{\sum g_i}$. Indeed the term of
degree $k$ in the logarithm has coefficient $(-1)^{k-1}/k$
and the $k$ blocks can be ordered in $k!$ ways.

We use the elementary vanishing property of this cumulant.
Suppose the slots split into two nonempty groups $E_1,E_2$
such that $\chi_B=\chi_{B\cap E_1}\chi_{B\cap E_2}$ for every $B$.
Then $\sum_B \chi_B\prod_{i\in B} t_i$ factors into two polynomials
in disjoint variables with constant term one. The coefficient
of $\prod_i t_i$ in its logarithm is $\kappa(g,h)$ by the
same expansion, so is zero.

In particular all lengths must have the same odd part for
$\kappa$ to be nonzero. Also $\chi(g,h)=1$, since agreement on
each block implies agreement on the union. Divide all lengths
by their minimum. All the indicators are unchanged, and the
combined sorted list now has the form
$1=w_1\le\cdots\le w_{r+s}$ with each $w_i$ a power of two.
If $w_{i+1}>\sum_{j\le i}w_j$, the condition of equal sums
on any subset splits at this gap. Indeed the difference of the
small sums has modulus strictly less than the common divisor
$w_{i+1}$ of all large terms. This would give vanishing.
Consequently
\[
       \sum_{j\le i}w_j\le 2^{i-1}
            \quad(1\le i\le r+s)
\]
by induction. The common sum of the two normalised lists is
therefore at most $2^{r+s-2}$.

Let $C_{r,s,n}$ be the sum of \eqref{kappa} over all ordered
pairs of lists of powers of two with combined minimum one and
sum $n$ on each side. Every positive integral dilation keeps
$\kappa$ unchanged. Summing over the common minimum gives
$L_n(z)$ and proves \eqref{cumulant}.

By \eqref{cross-e}, the generating function of the covariance
of the numerators is the stated multiple of $F_{r,s}$.
It is a proper rational function with poles at roots of unity,
so partial fractions give a quasi-polynomial for all $L\ge0$.
Suppose $r\le s$. In exponentiating \eqref{cumulant} we use
at most $r$ blocks, because each takes a left slot.
Thus all poles of $F_{r,s}$ have multiplicity at most $r$.
To attain multiplicity $r$ at $z=1$, each block must have exactly
one left slot. For a block with $j$ right slots the cumulant
is just $\chi$, since no proper partition contributes. The
normalised lengths on the right are $n2^{-q_i}$, with
$\sum_i2^{-q_i}=1$ and $n=2^{\max_i q_i}$. The largest
$q_i$ is at most $j-1$, by combining two smallest equal
parts repeatedly. Each $L_n$ contributes $1/n$ to the
coefficient of $(1-z)^{-1}$. The coefficient of $(1-z)^{-r}$
in $F_{r,s}$ is therefore $s![v^s]\Phi(v)^r$, which is
positive. The pole of the generating function in the theorem
at $z=1$ has multiplicity $r+2$, while the other poles have multiplicity
at most $r$. Extracting coefficients and dividing by
$p_r(L)p_s(L)$ proves \eqref{leading} using \eqref{asym}.
\end{proof}

\subsection{The largest orders of the roots of unity}\label{poles}
By a period of a quasi-polynomial we mean a positive integer
$P$ such that the function agrees with a polynomial on each
residue class modulo $P$. The size of possible periods is
already visible at small orders. Writing $L_j=L_j(z)$ temporarily, we find
\begin{align*}
 F_{2,2}&=2L_1^2-L_2,\\
 F_{3,3}&=6L_1^3-9L_1L_2+9L_2^2+4L_3-9L_4-12L_6 .
\end{align*}
The first identity gives $\Var(U_2)=32\binom L3-
16\lfloor(L-1)^2/4\rfloor$ for $L\ge1$, consistent with
\cite[Theorem 1]{Jed}. The second gives minimal period twelve
for the quasi-polynomial $\Var(U_3)$, from the primitive fourth
and sixth roots. In general the period must be divisible by the
order of each root of unity at which the generating function
has a pole. Indeed the generating function of a polynomial
on a residue class modulo $P$ is a linear combination of
derivatives under $z\,d/dz$ of $z^a/(1-z^P)$, $0\le a<P$.
Conversely the least common multiple of those
orders is a period, by partial fractions.

Here is a short way of reproducing the two identities.
Write $a_i(n)=[x^n](\sum_{d\ge0}x^{2^d})^i$ and let
$B_{r,s}(n)$ denote the sum of $\kappa$ over all ordered lists of
powers of two of common sum $n$, dropping the minimum condition.
Distinguishing the block of the first left slot gives
\[
 B_{r,s}(n)=a_r(n)a_s(n)
 -\sum_{i=1}^{r-1}\sum_{j=1}^{s-1}
 \binom{r-1}{i-1}\binom{s}{j}
 \sum_{h=1}^{n-1} B_{i,j}(h)a_{r-i}(n-h)a_{s-j}(n-h).
\]
Indeed $\chi$ is the sum over partitions of products of the
cumulants, by exponentiating the generating function in the
individual labels. Subtract $B_{r,s}(n/2)$ when $n$ is even
to obtain $C_{r,s,n}$. For $r\le s\le3$ the nonzero lists
$\sum_n C_{r,s,n}L_n$, in the order $11,12,13,22,23,33$, are
\[
 L_1,\quad L_2,\quad 3L_4,\quad -L_2,\quad
 -4L_3-3L_4,\quad 4L_3-9L_4-12L_6 .
\]

\subsection{Binary expansions and cancellation}
Write $k=\lfloor\log_2 n\rfloor$ and let $w$ be the number
of ones in the binary expansion of $n$. Cut the levels
$1,\ldots,k$ into consecutive stretches by ending a stretch
at each positive position of a set bit, including $k$.
Thus for $n=73=64+8+1$ the stretches have lengths three
and three.

\begin{lem}\label{budget}
A nonzero $C_{r,s,n}$ requires
\begin{equation}\label{bits}
                       k+2w\le r+s.
\end{equation}
In case of equality it is nonzero if and only if each
stretch can be assigned to the left or right list, using
$r-w$ levels on the left and $s-w$ on the right. More
precisely, for $k\ge1$ in the equality case,
\begin{equation}\label{boundary}
 C_{r,s,n}=(-1)^{w-1}2^{e-1}r!\,s!
       \sum_{\eta}3^{-e-b(\eta)},\qquad e=n\bmod 2,
\end{equation}
where $\eta$ runs over these assignments and $b(\eta)$
counts switches of sides between consecutive stretches.
For $k=0$ the equality case is $r=s=n=1$ with coefficient one.
\end{lem}
\begin{proof}
Suppose $\kappa\ne0$ for a normalised pair with common sum $n$.
Start each list with the distinct powers representing $n$ and
obtain the actual list by splitting powers of two into halves.
This uses $r-w$ and $s-w$ splits. Call a split of $2^i$ a
split at level $i$.

Every level $1\le i\le k$ must be used on at least one side.
Otherwise, on both sides the terms below $2^i$ have total less
than $2^i$. There are such terms by normalisation and there are
also terms at least $2^i$ since $n\ge2^i$. Equality of sums
on a subset would then factor at the gap, giving zero
cumulant. This proves \eqref{bits}. Moreover every stretch
must be covered by splits on a single side, even without
equality. Indeed a split at its lowest level descends from
a bit at or above its highest level.

In the equality case exactly one side splits at each level.
Conversely any admissible assignment can be performed from
top to bottom. At the top of each stretch each side has an
original bit there, and within a stretch one continues to
split the halves just created. This determines one pair of multisets,
one for each side. The output
multiplicities recover the assignment by carrying back to
the initial bit expansion on each side.

We show that the cumulant of every such pair is $(-2)^{w-1}$.
Use positive signs for slots on the left and negative signs
on the right. Each block in \eqref{kappa} must have signed
sum zero. If $k\ge1$ and $n$ is even, the two unit slots
have the same sign and must belong to the same block.
Merge them, then divide by two. This preserves the cumulant
and gives the same construction at $\lfloor n/2\rfloor$.
For odd $n$ there are three units of one sign and one of the
other. Putting them all in one block again contributes the
reduced cumulant. Otherwise there are two pairs in distinct
blocks, with three possible pairings. For each pairing the
merged values are zero and a signed two. Allowing them to
be in the same or different blocks gives cumulant zero,
since a zero slot factors off. Requiring distinct blocks
therefore contributes minus the reduced cumulant. In all
the factor is $1-3=-2$. The last step $n=1$ has two opposite
unit slots and cumulant one, proving the claim.

Finally count the orderings. At level zero the product of
the multiplicity factorials is $2\cdot3^e$. At a set bit
strictly between $0$ and $k$ it is two if the side is
unchanged and six at a switch. Indeed the split above
adds two entries to one side and the split here consumes
one on the selected side. All other levels contribute one.
The total denominator is $2^{w-e}3^{e+b(\eta)}$.
Multiply the cumulant by $r!\,s!$ divided by this denominator
and sum over the assignments.
\end{proof}

There is a sharp bound on the order of an individual root
without computing the full table.

\begin{prop}\label{pole}
For $3\le r\le s$ the largest order of a root of unity at
which the generating function in Theorem~\ref{exp} has a pole is
\begin{equation}\label{largest}
                2^{r+s-4}+2^{s-2}.
\end{equation}
For $4\le r\le s$ the largest odd order is
\begin{equation}\label{odd}
                2^{r+s-6}+2^{s-3}+1.
\end{equation}
In particular the period of the variance of $U_6$ is divisible
by $73$.
\end{prop}
\begin{proof}
Use $k,w$ and the necessary splitting conditions in the
proof of Lemma~\ref{budget}, with $C_{r,s,n}\ne0$.
For $w=1$ the production of a unit requires $k\le s-1$.
For $w\ge2$, \eqref{bits} shows that the only way to reach
\eqref{largest} or more is $w=2$, $k=r+s-4$. In this case
each level is used exactly once. If the second bit is at $j$,
the upper stretch of $k-j$ splits must be on one side,
and the lower stretch of $j$ on one side. Since both budgets
are positive the two sides are different. Thus $j$ is $r-2$
or $s-2$, proving the upper bound.

For the odd part of $n$, if $w=2$ the distance between the bits
is at most $s-2$, giving at most $2^{s-2}+1$. If $w\ge3$,
\eqref{bits} shows that to reach \eqref{odd} or more we must
have $w=3$, $k=r+s-6$ and the lowest bit at zero. The same
two stretches give the middle bit at $r-3$ or $s-3$. This
proves the second upper bound. These bounds apply to every
block in the exponential. In fact for a proper block both
budgets decrease by at least one. For the first bound, a proper block with shorter side
of size at most two has $k\le s-2$ for a single set bit
and $k\le 2+(s-1)-4=s-3$ for two or more. For the odd
bound, if the shorter side has size at most three,
three or more bits imply $k\le3+(s-1)-6=s-4$.
With one or two bits the odd part is at most $2^{s-2}+1$
by the distance estimate. For larger proper blocks apply
the bounds just proved with the two smaller sizes in
increasing order. Thus no
proper block reaches either bound in its stated range.

Both bounds have $k+2w=r+s$. At \eqref{largest} the two
stretches have sizes $s-2,r-2$, and at \eqref{odd} they
have sizes $s-3,r-3$. Lemma~\ref{budget} shows that the
respective coefficients do not vanish. The upper bounds,
including the fact that equality for the odd part requires
$n$ odd, exclude every other multiple in the respective
expansions. Thus primitive roots of both orders are poles.
\end{proof}

\subsection{The least period}
Write $P_{r,s}$ for the least period of the quasi-polynomial
in \eqref{cross-e}. Its power of two has a simple description.
Here $\nu_2$ denotes the two-adic valuation.

\begin{prop}\label{even}
For $1\le r\le s$ one has $\nu_2(P_{r,s})=s-1$. In particular,
\[
 P_{1,s}=2^{s-1},\qquad
 P_{2,s}=2^{s-1}\mathop{\rm lcm}_{1\le b\le s-2}(2^b+1)
                  \quad(s\ge2),
\]
with least common multiple one for the empty family.
\end{prop}
\begin{proof}
To produce a unit slot one side must perform a chain of splits
of length at least $\nu_2(n)$. This gives
$\nu_2(n)\le s-w$ and the same bound with $s$ decreased by one
in a proper block. Thus the only possible index of valuation
$s-1$ is $n=2^{s-1}$ in the single block. It suffices to show
$C_{r,s,n}\ne0$ there. Take $s\ge2$, the remaining case being
immediate. At least one of the two lists must be the chain
\[
             \mathcal L_s=(1,1,(2^i)_{1\le i\le s-2}),
\]
since all $s-1$ splits are needed on the side with a unit.

Hold this chain fixed on the right, and sum $\kappa$ over all
ordered left lists of $r$ powers of two totalling $n$. Denote
the sum by $T$. Every summand is odd. Indeed in \eqref{kappa}
only partitions into one or two blocks matter modulo two.
For each nonempty proper subset of the left slots there are
exactly two subsets on the right with its sum, since deleting
one specified unit from $\mathcal L_s$ leaves one copy of each
power through $2^{s-2}$. Pairing choices by complementation
gives $2^r-2$ balanced two-block partitions.

The number of summands is also odd. In $\F_2[[x]]$ put
$D=\sum_{i\ge0}x^{2^i}$, so $D^2=D+x$.
By induction $D^r=A(x)D+B(x)$ for polynomials of degree at
most $r-1$ with $A(0)=1$ and $B(0)=0$. For $s\ge4$ we have
$r-1<2^{s-2}$, so only the constant term of $A$ contributes
to $[x^n]D^r$. For $s=2,3$ the counts in order $1\le r\le s$
are $1,1$ and $1,1,3$. This proves that $T$ is odd.

There are $u=s!/2$ orderings of the chain. For $r<s$ we get
$C_{r,s,n}=uT$. For $r=s$ we must allow the chain on either
side and subtract the overlap. In fact
$\kappa(\mathcal L_s,\mathcal L_s)=-1$. For $s=2$ this
follows by counting the two balanced pairings. For $s>2$
putting the four unit slots in a single block contributes zero
since merging them gives a zero slot. Pairing opposite signs
into two distinct blocks also contributes zero, by allowing
the blocks to coincide and then subtracting the preceding
case. Pairing equal signs leaves just the cumulant for the
two shorter chains after division by two. This gives
$C_{s,s,n}=u(2T+u)$, nonzero for $s\ge4$ since $4\mid u$,
and nonzero by the small table for $s=2,3$. Thus a primitive
$2^{s-1}$st root is a pole.

For $r=1$ all indices are powers of two. For $r=2$, indices
with two set bits have odd part $2^b+1$ for $1\le b\le s-2$
by the stretch condition. For each such $b$ take
$n=2^{s-2-b}(2^b+1)$. The right side takes all levels in
Lemma~\ref{budget}, giving a nonzero coefficient. No proper
block has this odd part, and no strict multiple can occur
since it would need at least two set bits and a higher top
position. This proves the claimed formula.
\end{proof}

\begin{thm}\label{period}
Let $\gamma>1$ solve $\gamma^{-1}+\gamma^{-3}=1$. For
$2\le r\le s$,
\begin{equation}\label{p-growth}
         s+2^{r/2}\ll \log P_{r,s}\ll (r+s)\gamma^{r+s}.
\end{equation}
In particular the least period of the variance of $U_r$
grows doubly exponentially with $r$.
\end{thm}
\begin{proof}
The possible indices $n$ of a factor $L_n$ in the expansion
of $F_{r,s}$ satisfy $k+2w\le r+s$ by Lemma~\ref{budget}.
Encode $n$ as a binary word, charging one for each zero
and three for each one. The total cost is at most $r+s+1$.
The number of words of exact cost $j$ is at most $\gamma^j$
by induction on the last letter. The period divides the
product of the possible indices, each at most $2^{r+s}$,
giving the upper bound.

For the lower bound Proposition~\ref{even} gives the term
$s$, so we may assume $r$ large. Write $r=2m+a$ with
$a\in\{1,2\}$, and set
\[
       k=r+s-2m,\qquad t=s-m=k-m-a,\qquad d=k-2m+1.
\]
We construct many distinct indices $n$ with exactly one
set bit in each residue class modulo $m$. Begin with bit
positions $d,d+1,\ldots,k-m-1$ and $k$. They include $t$.
For each $d\le i<t$ independently keep $i$ or move it to
$i+m$. Always $w=m$ and the top position is $k$, so
$k+2w=r+s$. Assign the levels through $t$ to the right
and the others to the left. Since $t$ is a set bit this
is an admissible assignment in Lemma~\ref{budget}. Hence
$C_{r,s,n}\ne0$.

Every such $n$ is divisible by $2^m-1$. Any positive multiple
of $2^m-1$ has at least $m$ set bits, the sturdiness property
in \cite[Corollary 7, base two and divisor one]{CLMSW}.
For completeness, reduce its bit
positions modulo $m$ and replace two copies of any residue
by one of its successor cyclically. The number of terms
decreases, the sum of the powers is preserved modulo $2^m-1$,
and the final nonempty set of distinct residues must be the
full set. Thus every strict multiple of our $n$ violates
\eqref{bits} since its top position increases. The index
$n$ itself cannot occur in a proper block, again by
\eqref{bits}. The single term $C_{r,s,n}L_n$ therefore forces
a pole at a primitive $n$th root of unity.

The integers $n/(2^d(2^m-1))$ form a run of $N=2^{t-d}=2^{m-a-1}$
consecutive integers, since moving position $i$ to $i+m$
adds $2^{i-d}$ to the quotient. They all exceed
$2^{k-d-m}=2^{m-1}$. Their least common multiple is at least
their product divided by $(N-1)!$. Indeed each prime power
$p^j$ divides at most $1+\lfloor(N-1)/p^j\rfloor$ terms.
Counting the contributions beyond the first gives the
factorial bound. Since all the indices divide $P_{r,s}$,
\[
      \log_2 P_{r,s}\ge N(m-1)-N\log_2 N=aN,
\]
as required.
\end{proof}

\section{Joint Gaussian limits}\label{gauss}
We work with the independent signs in \eqref{shifted}. A
translation of a set of shifts translates the input sequence
by the same amount. We first keep one representative of each
class. The estimates on the endpoints will then identify the
limits of all translates.

\subsection{Two estimates for polynomials of signs}
For finitely many independent signs $\xi_i$ consider
a real homogeneous polynomial
\[
        P=\sum_{i_1,\ldots,i_d}
                  K(i_1,\ldots,i_d)\xi_{i_1}\cdots\xi_{i_d}
\]
with a symmetric kernel $K$ vanishing on repeated indices.
Write $\|K\|_2$ for the square root of the sum of its squared
entries. Then $\E P^2=d!\|K\|_2^2$. A split of the slots
into two nonempty parts views $K$ as a matrix with the
indices of the first part labelling rows and the others
labelling columns.

\begin{lem}\label{diagram}
For each $d,p<\infty$ with $d$ a positive integer and $p\ge2$,
a polynomial of degree at most $d$ in the signs satisfies
\begin{equation}\label{mom}
                 \|P\|_p\le C_d p^{d/2}\|P\|_2 .
\end{equation}
Consider a fixed finite collection of homogeneous polynomials
of positive, possibly different, fixed degrees as above, with
kernels varying along a sequence. Suppose the covariances
converge and the operator norms of every nontrivial matrix
split of the entrywise absolute kernels tend to zero.
Also suppose that for degree one the largest absolute
coefficient tends to zero. Then the joint law tends to
the centred Gaussian law with the limiting covariances,
with convergence of joint moments.
\end{lem}
\begin{proof}
Expand a product of the polynomials. Call the slots belonging
to each factor a row in the expansion. A contributing assignment
of indices admits a pairing of all slots with equal indices in
each pair. No pair lies in a single row. For an upper bound
take absolute values and sum over all such pairings, allowing
different pairs to take the same index.

For a fixed pairing, connect rows by the pairs between them.
Contract any two neighbouring tensors over all their shared
edges. The resulting tensor has Euclidean norm at most the
product of the two norms, by Cauchy--Schwarz. This does not
create any loops since all edges between the two vertices
are used. Repetition bounds the full sum by the product of
the original norms. There are at most $(pd)^{pd/2}$
pairings of $p$ rows of size $d$. This proves \eqref{mom} for homogeneous
polynomials at even powers $p$. Reduce monomials by $\xi_i^2=1$
and group by degree, using orthogonality and the triangle
inequality, then increase $p$ to the next even integer.

If a component has at least three rows, some row is joined
to two different neighbours. Start the contraction with that
row and one neighbour. Matrix multiplication bounds the
Euclidean norm of the result by the operator norm of the split
of the first absolute kernel times the Euclidean norm of the
other kernel. Thus all such contributions are $o(1)$.

For components consisting of two rows, the expectation is
counted by pairing whole rows whose index sets agree. The sum
over each pairing of rows, without restrictions between pairs,
is the product of the covariances. It remains to justify the
multiplicities in this count. An assignment which supports
two different pairings of rows has at least four rows with
the same index set. If its size is at least two, exchange
one pair of matching slots between the two row pairs. This
gives a connected component on four rows and so the absolute
contribution is $o(1)$. For size one use the maximum coefficient
bound on two rows and Cauchy--Schwarz on the other two. Remaining
pairs cost bounded factors. Since the number of pairings is
fixed, overcounting costs $o(1)$ in all cases. These are
Wick's moments. Convergence in law follows by the method
of moments applied to real linear combinations, using
moment determinacy of the normal distribution.
\end{proof}

We will need a stronger estimate for a cubic polynomial
after conditioning on a few signs at the ends of an interval.

\begin{lem}\label{smallnorm}
Suppose $d=3$, $\|K\|_2\le1$ and the operator norm of the
entrywise absolute kernel in the split of one slot from two
is at most $\delta\le1$. For even $p\ge2$ with
$p\delta^{1/6}\le1$ one has $\|P\|_p\le C\sqrt p$.
\end{lem}
\begin{proof}
In the pairing argument let $t$ rows belong to components
of more than two vertices. In these components a maximal
matching has at least $t/6$ edges, since the endpoints
of each matched edge together with their neighbours cover
at most six vertices. Contract the matched pairs first,
in each case using all their shared edges. Neither row
can exhaust all three slots in this contraction. The same
operator norm estimate as above saves a factor $\delta$
per matched edge. The choices of the $t$ rows cost at most
$2^p$. There are at most $(3p)^{3t/2}$ pairings on these
rows and at most $p^{(p-t)/2}(3!)^{(p-t)/2}$ ways to
pair whole rows and their slots on the rest. Hence
\[
   \E |P|^p\le C^p p^{p/2}
                  \sum_{t=0}^p(p\delta^{1/6})^t.
\]
Taking $p$th roots proves the estimate.
\end{proof}

\subsection{Removing close vertices}
Fix finitely many bounded intervals with lengths comparable
to $H$ and endpoints $O(H)$, and finitely many $(r,A)$.
The constants below may depend on the collection. Put $D=D_r$,
$m=m_r$. Choose an integer $K$ larger than twice the greatest
span of any of the shift sets, and at least two. For $r\ge2$
in $H^{-D/2} U_r(J)$ discard the cubes with two distinct
labelled vertices at distance at most $2K$. Prior to this step
we have already removed the cubes with a zero increment.
There are $O(H^{D-1})$ further deletions, since each imposes
one of finitely many nontrivial linear constraints with bounded
integer right side. By the single-sequence law and
Lemma~\ref{support}, the cost in $L^2$ is $O(H^{-1/2})$.
By \eqref{mom} the same holds in every fixed $L^p$ with
$p\ge2$.

Each remaining monomial is a product of $m|A|$ distinct
signs. Collect its indices $(c,j)$ into groups by ordering
the integer coordinates $j$ and splitting at each gap
greater than $K$. There are exactly $m$ groups. Each is a
translate of $A$, and its least integer is the value of the
corresponding vertex. Equality of two supports forces agreement
of the orders, of the sets of shifts up to translation and
of the vertex sets. This also applies if one or both polynomials
are replaced by
\begin{equation}\label{lin}
              H^{-1/2}\sum_{n\in J} a_A(n)
\end{equation}
with a single group per monomial. These last sums are used
for order one. In particular different representatives or
orders give zero covariance for the retained polynomials.

\subsection{The rank calculation}
For $r\ge2$ put $d=m|A|$. The retained polynomial just
constructed has a symmetric kernel with bounded Euclidean norm,
by \eqref{diag} and the deletion bound. In the split with
$k$ slots on the row side, a fixed list of $k$ indices
determines at least $\lceil k/|A|\rceil$ vertex values once
each index has been assigned to a vertex and to a member
of $A$. There are only boundedly many assignments.
Any $j$ distinct cube vertices correspond to linear forms
of rank at least $1+\lceil\log_2 j\rceil$. Indeed if their
vectors of bits have affine span of dimension $e$, projection
to some $e$ coordinates is injective on that span, giving
$j\le2^e$. Adjoining the leading coordinate one gives the
rank assertion. Thus with
\[
                   b(k)=1+\lceil\log_2\lceil k/|A|\rceil\rceil
\]
there are $O(H^{D-b(k)})$ cubes compatible with the row.
Fixing a nonzero minor determines its variables after the
others have been chosen. The maximum absolute row sum is
$O(H^{D/2-b(k)})$, and the analogous column sum uses $b(d-k)$.

For $1\le k<d$,
\begin{equation}\label{strict}
                      b(k)+b(d-k)>D.
\end{equation}
The larger side, if strictly larger, determines more than
half the vertices and hence has full rank. For equal sides
we use $2r>r+1$. The operator norm is at most the square
root of the product of these two row and column bounds, so is
$O(H^{-1/2})$. For \eqref{lin} a single index determines the
position up to boundedly many choices. Thus every nontrivial
split has absolute row and column sums $O(H^{-1/2})$.
In degree one the maximum coefficient is $H^{-1/2}$.

\begin{proof}[Finite-dimensional convergence in Theorem~\ref{fields}]
Apply Lemma~\ref{diagram} to the retained polynomials and
\eqref{lin}. Within one order $r\ge2$ and one representative,
\eqref{diag} and \eqref{asym} give for scaled intervals $I,I'$
a limiting covariance of
\[
                 \frac{4^r r!}{(r+1)!}|I\cap I'|^{r+1}
\]
for the numerators divided by $H^{D/2}$. The formula is
continuous in the endpoints and allows the scaled lattice
endpoints to converge to the indicated real ones. Multiplying
by $H^D/p_r(|J|)$ for each interval gives \eqref{covlimit}.
For \eqref{lin} the limiting covariance is $|I\cap I'|$.
The order-one average is the square of the ordinary interval
mean. Squaring \eqref{lin}, multiplying by $H^2/|J|^2$ and
subtracting $H/|J|$ gives \eqref{Z1} in the limit.
For any finite set of endpoints this argument applies
simultaneously to all the adjacent grid values used in the
interpolation. Those at the same limiting endpoints have
identical limits.
\end{proof}

\section{Both endpoints and every nested chain}\label{endpoints}

\begin{lem}\label{holder}
For $L\le |J|,|J'|\le 2L$ let $\Delta$ be the sum of the
absolute differences of the two left and the two right
endpoints. For any fixed $p\ge2$,
\begin{align}
 \|R_r(J)\|_p&\ll_{r,p} L^{-D_r/2},\label{single}\\
 \|R_r(J)-R_r(J')\|_p&\ll_{r,p}
                         L^{-D_r/2}(\Delta/L)^{1/2}.\label{diff}
\end{align}
The bounds apply to any one sequence \eqref{shifted}.
\end{lem}
\begin{proof}
For $p=2$, \eqref{single} follows from \eqref{diag}.
To compare the numerators one need only count cubes having
a vertex in $J\mathbin\triangle J'$. For each of the
$O(\Delta)$ possible values of this vertex there are
$O_r(L^r)$ choices of the increments. The bounded multiplicity
in Lemma~\ref{support} bounds the second moment of the
difference by $O_r(\Delta L^r)$. The change of normalisation
has relative size $O_r(\min(1,\Delta/L))$, by the formula for
$p_r$. These bounds prove \eqref{diff}. Apply \eqref{mom}
to the resulting polynomials in the single sequence of signs.
\end{proof}

We give details on how we use these moment estimates, as the
pointwise supremum in variation is sensitive to small changes
of the endpoints.

\subsect{Continuity}
Use the sum norm on pairs of endpoints. On any compact
subset of $u<v$, the scaled fields have bounded $p$th moments
at each point, and the $L^p$ norm of any difference at distance
$\delta$ is $O(\delta^{1/2})$. For grid values this follows
from Lemma~\ref{holder}, with constants enlarged on the compact
set. For $\delta\ge1/H$, average the corresponding bounds
at the corners. For smaller distances the interpolated slope
on a cell has $L^p$ norm $O(\sqrt H)$ in each coordinate,
giving the same estimate by following coordinate segments.
Use a slightly larger compact neighbourhood for these arguments.

For clarity, on a fixed square contained in $u<v$ the maximum
of the increments across adjacent dyadic vertices at level $j$
has $L^p$ norm $O(2^{-j/2+2j/p})$, by summing $p$th moments.
The series of these maxima weighted by $2^{j\theta}$ converges
in $L^p$ when $\theta<1/2-2/p$. Together with one base value
it bounds the $\theta$-H\"older norm. To see this, approximate
two points by their dyadic corners starting at a mesh comparable
to their distance. At the first level only boundedly many
edges are needed, and passing to the next corners uses boundedly
many finer edges at each level. A finite cover by such squares
gives the compact version. The Gaussian fields obey the same
increment estimates by the volume of the symmetric difference
of two Cartesian powers, using Cauchy--Schwarz for the square
in \eqref{Z1}. This reasoning on a countable dense set gives
the stated continuous versions as well.

Fix $1/q<\theta<1/2$. Taking $p$ as large as needed gives
bounds in every finite moment for these H\"older norms.
In particular the interpolated processes are tight in the
uniform topology by Arzel\`a--Ascoli. Their finite-dimensional
limits identify the limit law. Shifting every integer argument
by a fixed amount changes the scaled coordinates by $O(1/H)$.
This proves the assertion about translates.

\subsect{Compact ranges of lengths}
Fix $K>1$ and let $\D_K$ be the part of $\D$ with $|I|\le K$.
Along a nested chain the sum of the endpoint distances of
successive members is just the total increase in length,
at most $K$. Thus for $s=1/\theta$,
\begin{equation}\label{contvar}
 \V_s(F)\le K^{1/s}[F]_\theta,\qquad
 \V_q(F)\le (2M(F))^{1-s/q}\V_s(F)^{s/q}.
\end{equation}
Here $[F]_\theta$ is the H\"older seminorm. In particular
variation of order $q$ is continuous in the uniform topology
on any ball of bounded $\theta$-H\"older norm, and its moments
are controlled by those of that norm.

There is a small distinction between the admissible scaled
lattice points and $\D_K$. With the half-open interval convention
every admissible lattice point belongs to $\D_K$. Conversely,
apply to both endpoints of every interval the convex combination
with weight $\eta$ on the corresponding endpoint of a fixed
interval centred at zero of length $(1+K)/2$. The new intervals
have slack at least $c_K\eta$ in the length bounds and
$c_{K,B}\eta$ in the two linear distance bounds. Round the
left endpoints down and the right endpoints up to multiples
of $1/H$. This preserves inclusion, and for $\eta=H^{-1/2}$
and large $H$ it also covers the possible additional $1/H$ in
distance to the last lattice point. The resulting map sends
chains into admissible lattice chains while moving every
endpoint by $O_K(\eta)$.

For a function with bounded $\theta$-H\"older norm the
difference of its values on the original chain and the rounded
one is uniformly $O_K(\eta^\theta)$ times that norm.
The $s$-variation of the difference is bounded by the first
part of \eqref{contvar} on the two chains. The second part
thus shows that the discrepancy between the two suprema of
$q$-variation tends uniformly to zero on such a ball. The
same is immediate for $M$. Consequently the compact-range
functionals converge in law. For example, on the compact
H\"older ball approximate each bounded continuous test of the
functionals by a continuous extension to the ambient space
of continuous functions, then use the uniform moment bounds
to remove the ball. These bounds also give convergence of
all absolute moments. In order one, adding back $H/|J|$
gives the same assertions for $HV_1$, since its deterministic
part interpolates to $1/|I|$ with bounded Lipschitz norm
on each compact set.

\subsect{Large lengths}
Uniformly on a dyadic range $L\le |J|\le2L$ in the family,
the argument with scaling parameter $L$ bounds the $L^p$
norm of $M(R_r)+\V_q(R_r)$ by $O(L^{-D_r/2})$ for each
$p\ge2$. The same bound holds on the corresponding real
intervals for $Z_{r,A}$, by scaling white noise.
For $V_1$ use $d_1(L)=1/L$ as well. The bound extends to
all lengths at least $L$. Indeed a chain uses at most two
endpoints per dyadic group for the changes between groups.
Therefore one can sum the variations and twice the maxima
over the groups.

To justify removal of an upper cutoff, use an integer
$K_0>4B+6$ and a positive integer $L$ at least the lower
length bound. Write $\V_q^{\le K_0 L}$ for the truncated
operation and use similar superscripts for other restrictions.
Whenever the original upper cutoff is at least $K_0 L$,
\begin{equation}\label{truncate}
 0\le \V_q(F)-\V_q^{\le K_0 L}(F)
              \le 2M^{\ge L}(F)+\V_q^{\ge L}(F).
\end{equation}
Retain the part of a chain below length $L$ and append an
interval of length $K_0 L$ containing the observation point
and all the retained intervals. This changes the arrival
value at the crossing by at most $2M^{\ge L}$, and the rest
is estimated by the tail variation. Chains entirely on one
side satisfy the same inequality. The proof works also on
the line. Thus after scaling by $H^{D_r/2}$ the error with
$L=KH$ costs $O(K^{-D_r/2})$ in each fixed $L^p$, for integer
$K$. For the maximum the same conclusion follows directly.
This proves Theorem~\ref{fields} and the order-one assertion
of Theorem~\ref{raw}.

\section{The largest change of the original moments}\label{largestchange}
Let $r\ge2$. On $\J_H(0)$ write
\[
  Y_H(J)=H^{D_r/2}R_r(J),\quad
  b_H(J)=H^{D_r/2}d_r(|J|),\quad
  b_*=H^{D_r/2}d_r(H).
\]
Let $T_H=M(Y_H)+\V_q(Y_H)$. We have $b_*\to\infty$ and all fixed moments of $T_H$ are
bounded. The deterministic function $b_H$ decreases to zero
for large $H$ and has both maximum and variation $b_*$. The
moment $V_r$ is nonnegative, by writing its unnormalised sum
as a sum of squares in the last increment. Also $Y_H$ tends
to zero uniformly over intervals whose lengths tend to infinity,
almost surely, by the dyadic tail bound. Thus
\begin{equation}\label{MV}
 b_*-T_H\le M(b_H+Y_H)\le \V_q(b_H+Y_H)\le b_*+T_H,
\end{equation}
since every interval can be enlarged indefinitely.

\begin{lem}\label{onedrop}
In probability,
\[
     \V_q(b_H+Y_H)-M(b_H+Y_H)\longrightarrow0 .
\]
\end{lem}
\begin{proof}
Restrict to $T_H\le K$ with $K$ fixed. Consider a chain whose
variation is within $1/H$ of the supremum. The nonnegative
deterministic drops $d_i$ on it have sum at most $b_*$ and
$\ell^q$ norm at least $b_*-2K-1/H$. Since
\[
              \sum_i d_i^q\le b_* \max_i d_i^{q-1},
\]
one of the drops is at least $b_*-O_q(K+1)$. The other
deterministic drops have sum $O_q(K+1)$, so all actual
changes apart from this one have $\ell^q$ norm $O_q(K+1)$.
The exceptional change has modulus at most $M(b_H+Y_H)$ by
nonnegativity. Adding $O_q((K+1)^q)$ to the $q$th power
of this maximum changes its $q$th root by $o(1)$ as $H\to\infty$
for fixed $K$, by \eqref{MV}. Now let $K$ tend to infinity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{raw} for $r\ge2$]
For every fixed $\delta>0$ the difference between $b_*$ and
the largest $b_H$ at lengths at least $(1+\delta)H$ tends
to infinity, by \eqref{asym}. On $T_H\le K$ the maximum
can therefore be computed at lengths between $H$ and
$(1+\delta)H$ for all large $H$. After subtracting $b_*$ it
is bounded below by the signed supremum of $Y_H$ on intervals
of length exactly $H$ and above by the signed supremum on
that short range. The lower supremum converges to $S_{r,A}$.
Indeed the possible scaled left endpoints at length $H$ fill
$[-B-1,B]$ to within $O(1/H)$, and the endpoint fields are
tight in the uniform topology. The upper supremum converges
to the corresponding supremum on $\D_{1+\delta}$, which
decreases almost surely to $S_{r,A}$ as $\delta\downarrow0$.
These comparisons hold jointly with the compact-range
functionals, by their joint convergence. Removing the
restrictions using \eqref{truncate} and the moment bounds
proves the asserted joint limit with Lemma~\ref{onedrop}.
The two centred quantities are bounded in modulus by $T_H$
by \eqref{MV}. This gives convergence of absolute moments
and the first-order assertions by \eqref{asym}.
\end{proof}

\subsection{The location and length of a maximiser}

\begin{proof}[Proof of Theorem~\ref{selector}]
For every interval of signs of length $L$ one has
\begin{equation}\label{positive}
                          V_r(J)\ge c_r/L.
\end{equation}
Indeed, summing over the origin and last increment gives
a square for each choice of the other increments. Keep the
terms with first increment zero and all intermediate increments
of modulus at most $L/(4r)$. There are $\gg_r L^{r-2}$ choices
and the inner sum being squared counts at least $L/2$ origins.
In view of the uniform decay at large lengths this proves
attainment.

We first record where the winning interval starts. For the
independent Gaussian noise in \eqref{Z}, take its component
along the unit vector proportional to
\[
           g(t)= t_1\ind_{[-B-1,B+1]^{D_r}}(t).
\]
Its integral over $[u,u+1]^{D_r}$ before normalisation is
$u+1/2$. Consequently the curve on intervals of length one
is a continuous random curve plus $G(u+1/2)$, where $G$ is
an independent nondegenerate normal variable. For any fixed
continuous curve, its maximum after addition of this affine
function is convex in the slope. At a slope with two distinct
maximisers this convex function has two different supporting
slopes and is not differentiable. Such slopes have measure zero.
Conditioning on the remaining curve proves uniqueness.
Taking the maximum over just $[0,1]$ and $[-1,0]$ gives the
stated expectation bound, since the two values are independent
normals with variance $r!\,(r+1)!$.

By the argument for \eqref{raw-e} the length divided by $H$
tends to one in probability. On any compact endpoint range
containing these short intervals the scaled centred fields
converge, and at a maximiser their value is at least the
largest value on intervals of length $H$. Thus every limit
point of the selected endpoints must maximise the limiting
curve on intervals of length one. More explicitly, discard the event of length above $2H$,
of probability tending to zero. The endpoints then range
over a compact set. In any joint subsequential limit of
the compact fields and the endpoints, evaluation there is
continuous, and the maximum over grid intervals of length
$H$ converges jointly to the maximum of the limiting curve.
Thus the inequality holds almost surely in the limiting
joint law. Uniqueness identifies the endpoints in that law.
This argument applies to a finite collection of pairs at once.
The large length approximation \eqref{truncate} then gives
joint convergence with the unrestricted functionals.

We next quantify the length. For large $H$, every admissible
interval $J$ of length $H+l$ with $1\le l\le H$ can be
compared with an admissible interval $J_0$ of length $H$
at endpoint distance $O_B(l)$. Project the left endpoint
onto the admissible integer range
$[1-H-\lfloor BH\rfloor,\lfloor BH\rfloor]$.
By differentiation in \eqref{asym},
\[
 d_r(H)-d_r(H+l)\gg_r l/H^2.
\]
Thus $J$ can win only if $R_r(J)-R_r(J_0)\gg_r l/H^2$.
The $L^2$ bound in \eqref{diff} is
$O(H^{-(r+2)/2}\sqrt l)$. For any polynomial of degree
at most $m_r$ in the single sequence of signs, \eqref{mom}
and Markov's inequality give
\[
 \Pp\{|P|>t\|P\|_2\}\le C_r\exp(-c_rt^{2/m_r})
\]
by taking $p$ of order a small constant times $t^{2/m_r}$
for large $t$. A union bound over these $O_B(H^2)$
intervals with $l\ge k$ gives
\begin{equation}\label{union}
            C H^2\exp\big(-c(H^{r-2} k)^{1/m_r}\big).
\end{equation}
For $|J|>2H$ compare instead with one fixed interval of
length $H$. The deterministic gap is $\gg_r 1/H$.
A centred fluctuation of this size on the reference interval
has probability at most $C\exp(-cH^{(r-1)/m_r})$. On a
dyadic range $L\le |J|\le 2L$ with $L\ge 2H$ the union
bound from \eqref{single} costs at most
$C L^2\exp(-c(L^{r+1}/H^2)^{1/m_r})$. Summation preserves
the bound for the reference interval with adjusted constants.
This proves the result for $r\ge3$.

At $r=2$, \eqref{union} suffices for $l>\sqrt H$. For
$1\le l\le\sqrt H$ write $U=U_2$. With $p$ an even integer
in $[C_0\log H,C_0\log H+2]$, for any fixed $C_0\ge1$ we claim
\begin{equation}\label{edge}
      \|U(J)-U(J_0)\|_p\ll_B H\sqrt{pl}+p^2l\sqrt H
\end{equation}
for all sufficiently large $H$ depending on $B,C_0$.
Put $E=J\mathbin\triangle J_0$, so $|E|\ll_B l$. All cubes
left after cancellation have a vertex in $E$. Those with at
least two vertex slots in $E$ number $O_B(l^2 H)$ since two
different vertex forms are linearly independent. Those with
a repeated vertex number $O_B(lH)$ since a vertex value
and a nontrivial equality of vertices give two independent
conditions. Zero increments are already absent from $U$.
Bounded character multiplicity and \eqref{mom} therefore
give the second term on the right of \eqref{edge} for the
union of these two classes.

Condition on all signs in $E$. The remaining terms form
a homogeneous cubic polynomial in the other signs. Each
triple of distinct remaining vertices determines the fourth
in boundedly many ways by the parallelogram identity. The
absolute coefficients are bounded and there are $O_B(lH^2)$
terms. For the matrix of the symmetric kernel, with one
index labelling rows and two labelling columns, the absolute
row and column sums are respectively $O_B(lH)$ and $O_B(l)$.
Indeed fix also the vertex in $E$ and use independence of
any three of the four vertex forms. The operator norm of
the absolute matrix is at most $O_B(l\sqrt H)$. Dividing
by a sufficiently large constant times $H\sqrt l$ gives
Euclidean norm at most one and operator norm $O_B(\sqrt{l/H})$.
Lemma~\ref{smallnorm} applies uniformly in the conditioning
for all large $H$, proving \eqref{edge}.

The change of denominator contributes at most
$O_B(p^2 l\sqrt H)$ in $L^p$ after multiplying the difference
of centred moments by $p_2(H+l)$, using \eqref{mom} and
\eqref{diag} for $U(J_0)$. A win requires a difference
on this scale of at least $c lH$. For $l\ge C_1p$ the
ratio of the $L^p$ bound to this threshold is at most
$C_B(C_1^{-1/2}+p^2/\sqrt H)$. Choose $C_1$ sufficiently
large and then $H$ sufficiently large to make this less
than $1/2$. Markov's inequality gives $2^{-p}$ for each
comparison, so summing with $C_0$ sufficiently large proves
\eqref{width}.
\end{proof}

\section{An estimate independent of the number of large scales}\label{large}

We next prove the analytic estimate for the deterministic
transfer. For a length $T$ put $V_{r,T}(f;n)=V_r(f;[n,n+T)\cap\Z)$,
with $r$ fixed throughout this section. We need decay of a
variation on all lengths above $K$ from information on a single
length $T\le K$. A sum of a separate error for each large
length would not give this.

\begin{prop}\label{tail}
Suppose $|f|\le1$ on $\Z$ and $f$ is supported on at most
$N$ points. Let $Q$ be an interval of at most $N$ integers
and $1\le T\le K$ be integers. For $x\in Q$ use $\J_K(x)$.
Then
\begin{equation}\label{tail-e}
 \sum_{x\in Q}\left(M(V_r(f))^2+\V_q(V_r(f))^q\right)
           \ll_{r,B,q}\sum_{n\in\Z}V_{r,T}(f;n)^2+\frac{TN}{K}.
\end{equation}
For an arbitrary real sequence bounded in modulus by one and
any nonempty interval $Q$, if the lengths at $x\in Q$ are
restricted to $1\le |J|\le |Q|$, then
\begin{equation}\label{allp}
        \frac1{|Q|}\sum_{x\in Q}\V_q(V_r(f))^p\ll_{p,r,B,q}1
                          \quad(0<p<\infty).
\end{equation}
\end{prop}

We use the Gaussian comparison of \cite[Section 3]{Var} in a form that
only needs the ordinary arithmetic--geometric mean inequality
after Gowers--Cauchy--Schwarz. The proof of the proposition
is given here to keep the arithmetic implication independent
of a second manuscript.

\subsection{Comparison on real centres}
Write $D=r+1$, $m=2^r$ and $e(x)=(x,0,\ldots,0)$. On $\R^D$
use the Gaussian probability density
\[
  \gamma_t(y)=c_r t^{-D}
       \exp\left(-\frac{\sum_{\omega}|v_\omega(y)|^2}{2mt^2}\right).
\]
The quadratic form in the exponent is positive definite
because the origin and its neighbours give independent
coordinates. The vertex marginals all have the same centred
Gaussian density $\nu_t$ of variance $(r+1)t^2$, as seen by
using the coordinates $n+\sum h_i/2,h_1/2,\ldots,h_r/2$.
Write $P_t$ for convolution with $\nu_t$.

Keep the data on the lattice. For $x\in\R$ put
\[
 F_x=\sum_{w\in\Z^D}\left(\prod_{\omega} f(v_\omega(w))\right)
                 \delta_{w-e(x)},\quad
 Y_t(x,y)=(\gamma_t*F_x)(y),\quad W_t(x)=Y_t(x,0).
\]
If $S^2=s^2+t^2$ and $\E_s$ averages $y$ with density
$\gamma_s$, then
\begin{equation}\label{compare}
 \E_s Y_t(x,y)=W_S(x),\qquad
 |Y_t(x,y)|\le\prod_\omega W_t(x+v_\omega(y))^{1/m},\qquad
 W_t(x)\ge0 .
\end{equation}
The equality is Gaussian convolution. For the other assertions
the weight at a vertex is
$\exp(-|v_\omega(w)-x-v_\omega(y)|^2/(2mt^2))$ and the
normalisation is common. Apply the cube Cauchy--Schwarz
inequality to the weighted inputs. To recall its proof,
fix all increments but one. Summation over the origin and
that increment gives a product of the sums on two opposite
faces with independent origins, a square for identical
inputs. Cauchy--Schwarz over the remaining increments copies
one face onto the opposite one in each of two factors.
Iterate in every direction to obtain the geometric mean of
the identical-input sums.

In particular $W_S\le P_s W_t$, and, with
$\delta_{s,t}(x)=P_s(W_t^2)(x)-W_S(x)^2$,
\begin{align}
  \E_s |Y_t(x,y)-W_S(x)|^2&\le\delta_{s,t}(x),\notag\\
  P_s(|W_t-W_S(x)|^2)(x)&\le\delta_{s,t}(x).
   \label{deficits}
\end{align}
For the first line bound the square of the product on
the right of \eqref{compare} by the arithmetic mean of
the squared vertex values. The second follows by expansion.
The integral of either bound is at most $E_t-E_S$, where
$E_t=\int_\R W_t^2$.

For $t\ge1$ we have $\|W_t\|_\infty\ll_r1$ and $E_t\ll_r N$.
Indeed a weight $t^{-D}\exp(-c|w-e(x)|^2/t^2)$ has bounded
lattice sum at every $x$. Summing with a vertex fixed at $u$
gives a bound $Ct^{-1}\exp(-c'|u-x|^2/t^2)$, by the change
to coordinates consisting of that vertex and all increments.
This last kernel has both of its marginal masses bounded.
A single factor $\ind_{\operatorname{supp}f}(u)$ therefore
suffices for the $L^2$ bound, by weighted Cauchy--Schwarz.

We also have
\begin{equation}\label{onet}
 E_t^{1/2}\ll_r\|V_{r,T}(f;\cdot)\|_{\ell^2}
                   +\min(1,T/t)\sqrt N .
\end{equation}
For $T\le t$ add an independent uniform integer cube
$z\in\Q_r([0,T)\cap\Z)$ to the parameter $w$ in the
product of $f$'s. Translating the summation over $w$ puts
the change in the Gaussian, bounded by
$C(T/t)t^{-D}\exp(-c|w-e(x)|^2/t^2)$ by differentiation.
The preceding marginal bound gives $L^2$ cost $O((T/t)\sqrt N)$.
After averaging in $z$ the cube Cauchy--Schwarz inequality
bounds the new product in modulus by the geometric mean of
$V_{r,T}(f;v_\omega(w))$. Take the arithmetic mean and apply the
same marginal bound. For $t<T$ the crude estimate suffices.

\subsection{Intervals at one scale}
First take $K=2^J$. Let $j\ge J$, $L=2^j$ and $S=2^bL$
with a sufficiently large fixed integer $b$. Write $Z_j=W_S$.
For a real $x$ write $\pi x$ for the nearest integer, using
the cells $[-1/2,1/2)$ and their translates. At $\pi x$ use
intervals $I$ in the admissible family with $L\le |I|<2L$.
Let $V_{2,j}$ be the variation at exponent two of $V_r(f;I)$
on these intervals, and define
\[
 \mathcal E_j(x)=\sup_I|V_r(f;I)-Z_j(x)|+V_{2,j}(\pi x).
\]

Writing $Q^*=\{x:\pi x\in Q\}$, we claim
\begin{equation}\label{short}
   \int_{Q^*}\sum_{j\ge J} \mathcal E_j(x)^2\,dx
            \ll\|V_{r,T}(f;\cdot)\|_{\ell^2}^2+TN/K .
\end{equation}

On the cell $w-e(x)+[-1/2,1/2)^D$ set
$K_I=p_r(|I|)^{-1}\ind_{\Q_r(I)}(w)$. Then
$\int K_I\,dF_x=V_r(f;I)$ and $\int K_I(y)\,dy=1$.
Use either the single function $p_1=K_I$ or a list
$p_i=K_{I_i}-K_{I_{i-1}}$ for a nested chain at this scale.
Both lists satisfy
\begin{equation}\label{pk}
 \sum_i|p_i(y)|\ll L^{-D}\ind_{|y|\le C L},\qquad
 \|p_i-p_i(\cdot-u)\|_1\ll \min(1,|u|/L).
\end{equation}
For the first estimate each cell enters at most once and
its normalised weight then decreases. For an integer shift
of size at most $L$ a change of membership forces one vertex
within $O_r(|u|)$ of a boundary, leaving $O_r(L^r)$ choices
of increments. A shift by $0<\theta<1$ in a single coordinate
costs $\theta$ times the unit shift by integration across
cells. Decomposing the shift coordinate by coordinate gives
the real estimate.

We estimate the Euclidean norm over $i$ of
$\int p_i\,dF_x-Z_j(x)\int p_i$. First replace $F_x$
by $Y_L(x,\cdot)\,dy$, then successively pass from $2t$
to $t$ with $t=2^{-h}L$, $1\le h\le j$. At step $h$ the
term is
\[
  \int a_i(y)(Y_t(x,y)-Z_j(x))\,dy,\qquad
  a_i=p_i-p_i*\gamma_{\sqrt3 t}.
\]
This follows from Gaussian convolution and $\int a_i=0$.
Include the initial term with $h=0$, $a_i=p_i$. By \eqref{pk},
\[
         \max_i\|a_i\|_1\ll 2^{-h},\qquad
         \sum_i|a_i(y)|\ll\gamma_s(y),\qquad s^2=S^2-t^2.
\]
For the latter bound use $O(L^{-D})$ in a fixed multiple
of the ball of radius $L$ and the Gaussian tail outside.
A sufficiently large $b$ works uniformly. Cauchy--Schwarz
in each integral, then \eqref{deficits}, gives for the sum
of their squares the bound $C2^{-h}\delta_{s,t}(x)$.

The final change from $Y_1\,dy$ back to $F_x$ uses coefficients
$(p_i-p_i*\gamma_1)(w-e(x))$. Their absolute sum over $w$
for each $i$ is $O(1/L)$ by \eqref{pk}, since the convolution
at a cell centre averages integer shifts by a rounded Gaussian.
Their absolute sum over both $i$ and $w$ is bounded, using
the first bound in \eqref{pk} and the same rounding. The
atoms have modulus at most one, so this last step costs
$O(1/L)$ in the sum of squares.

All these bounds are independent of the choice of list.
Use the triangle inequality over $h$ in $L^2(dx;\ell^2_j)$.
For fixed $h$ the integral of the deficit sums to at most
\[
          \sum_{\ell=\max(0,J-h)}^{\max(J,h)+b-1} E_{2^\ell}
\]
by telescoping $E_{2^{j-h}}-E_{2^{j+b}}$ for $j\ge\max(J,h)$.
Thus the square root of the left side in \eqref{short}
is at most a constant times
\[
   \sqrt{N/K}+\sum_{h\ge0}2^{-h/2}
          \left(\sum_{\ell=\max(0,J-h)}^{\max(J,h)+b-1}
                           E_{2^\ell}\right)^{1/2}.
\]
Inserting \eqref{onet} costs at most a constant times
$\|V_{r,T}(f;\cdot)\|_{\ell^2}$ for its first term, by summability
of $2^{-h/2}\sqrt{b+h}$. For the second let $u=\log_2(K/T)$.
The square root of the sum of the squared minima is
$O(2^{h-u})$ for $h\le u$, and $O(\sqrt{1+h-u})$ otherwise,
by summing geometrically beyond the scale $T$.
The weighted sum is $O(2^{-u/2})$. This proves \eqref{short}.

\subsection{The dyadic sequence}
For a bounded nonnegative submartingale $(M_i)$, $0\le M_i\le C$,
on a finite time range ending at $n$, we use
\begin{equation}\label{mart}
  \int (\max_i M_i)^2+\int V_q((M_i))^q\ll_{C,q}\int M_n^2.
\end{equation}
The variation is over subsequences. For the maximum the first
passage of $u$ gives $u\,\mu\{\max M_i>u\}\le
\int_{\{\max M_i>u\}}M_n$. Integrating against $2\,du$ and
using Cauchy--Schwarz gives the bound. For stopping times $S\le T$
we have $\int|M_T-M_S|^2\le\int M_T^2-\int M_S^2$ by conditioning.
Stop successively when the change since the preceding stop
first exceeds $\lambda/2$, appending the last time and padding
by that time as needed. A change larger than $\lambda$ over
any subsequence requires a stop in the corresponding interval
of times, open at the left. Summing the stopped estimate shows
that the largest number of such jumps has integral at most
$4\lambda^{-2}\int M_n^2$. Sum over $\lambda=2^{-l}C$, $l\ge1$,
with weights $(2\lambda)^q$, to get \eqref{mart}. The argument
applies on an infinite measure space whenever it can be
exhausted by sets of finite measure in the initial sigma algebra,
by first restricting to those sets.

On a finite range $J+b\le j\le j_1$ take $X_{J+b}=x$ with
Lebesgue measure, and use independent increments
$X_{j+1}-X_j$ of densities $\nu_{\sqrt3\,2^j}$.
Reveal the positions in decreasing order of $j$.
Given the positions from $j+1$ up, $X_j$ has the law of
$X_{j+1}$ plus an independent increment of the stated density.
Indeed we may substitute $X_{j+1}$ for $x$ while holding all
increments fixed, and the revealed positions only determine
later increments. Each position has Lebesgue measure and the
first position revealed permits the exhaustion used above.
By \eqref{compare}, $W_{2^j}(X_j)$ is a bounded nonnegative
submartingale in that order. The right side in \eqref{mart}
is $O(E_{2^{J+b}})$.

Returning to $x$ costs
\begin{equation}\label{walk}
 \sum_{j=J+b}^{j_1}\int_\R
        \E |W_{2^j}(X_j)-W_{2^j}(x)|^2\,dx\ll E_{2^{J+b}} .
\end{equation}
For $j>J+b$ put $t=2^j$, $s=\sqrt3\,t$. The displacement
$X_j-x$ has density $\nu_{\sqrt{t^2-2^{2(J+b)}}}$, bounded
by a constant times $\nu_{\sqrt2 s}$. The latter is the
law of the difference of two independent variables $u,v$
of density $\nu_s$. Translating in $x$ bounds the integral
by a constant times
\[
  \int_\R \E |W_t(x+u)-W_t(x+v)|^2\,dx
     \le 4\int_\R \E |W_t(x+u)-W_{2t}(x)|^2\,dx
     \le 4(E_t-E_{2t})
\]
by \eqref{deficits}. The first displacement is zero and
the sum telescopes.

For a bounded error sequence $(e_i)$ its maximum squared
and its $q$-variation to the power $q$ are at most a constant
times $\sum_i|e_i|^2$. Thus \eqref{mart} and \eqref{walk}
apply also at the fixed point, with the same bound up to
constants. Exhaust the finite ranges to cover $(Z_j)_{j\ge J}$,
reversing the order back without changing the variation.
Estimate $E_{2^{J+b}}$ by \eqref{onet}.

\begin{proof}[Completion of Proposition~\ref{tail}]
Within each dyadic group the sum of the $q$th powers of
changes along any chain is bounded by the square of the
short variation since $0\le V_r(f;I)\le1$. Between groups
replace the values by $Z_j(x)$. Each group incurs at most
two endpoint errors and each error is bounded, so the sum of
their $q$th powers is bounded by $C\sum_j \mathcal E_j(x)^2$. The
changes of $Z_j$ are taken along a subsequence. Use the same
replacement for the maximum. Integration over $Q^*$ followed
by \eqref{short} and the dyadic bound proves \eqref{tail-e},
as the original operations at $\pi x$ are constant on unit
cells. Round a general $K$ down to a power of two and if
necessary use the crude estimate with $T=1$ when the original
$T$ exceeds that power, since then $T/K>1/2$.

For \eqref{allp} enlarge $B$ to $B+3$ in the first estimate
and restrict the input to an interval of length $O_B(|Q|)$
covering every interval in use. Take $T=K=1$. The points
in $Q$ where the variation with this enlarged parameter
and lengths at most $|Q|$ exceeds a sufficiently large
constant $A$ occupy at most a quarter of $Q$. For dyadic
$Q$, take maximal dyadic subintervals $P$ where these points
occupy more than half of $P$. They cover the exceptional
points and have total length at most $|Q|/2$. For $x\in P$
a nonexceptional point of its parent is within $2|P|$.
Every original admissible interval at $x$ of length at
least $|P|$ is allowed at that point with the enlarged
parameter. Thus the variation at $x$ is at most $A+1$
plus the variation on lengths at most $|P|$ with the
original parameter. Here the extra one pays for crossing
from one range to the other. Iterate inside the selected
intervals. Each generation loses at least half the measure,
giving \eqref{allp}. For arbitrary $Q$ use at most two
dyadic intervals with common length between $|Q|$ and
$2|Q|$ covering it.
\end{proof}

\section{Sampling a deterministic sequence}\label{sampling}

\subsection{The iterated limit}
Every fixed finite word of the labelled signs seen from
a uniform $x$ has the limiting law of independent uniform
signs under \eqref{normal}. Indeed all the nonconstant
characters of the word have mean tending to zero, after a
fixed translation of the shifts to make them nonnegative.
Only boundedly many points at the beginning are affected by
extension by zero. Thus Theorem~\ref{empirical} for an upper
length cutoff fixed before $X$ follows at once in the first
limit.

To remove that cutoff take an integer $D$ sufficiently large
in terms of $B,C$ that $f=a_A\ind_{[1,DX]}$ gives the same
values on every interval used at $x\in[1,X]$. At a fixed
auxiliary length $T$,
\begin{equation}\label{local}
 \limsup_{X\to\infty}\frac1X\sum_n V_{r,T}(f;n)^2\ll_{D,r} T^{-2}.
\end{equation}
The $O(T)$ boundary terms are negligible. The limiting second
moment on the interior is that of an independent sign word,
which is $O(T^{-2})$ by \eqref{single} and \eqref{asym}.
In \eqref{tail-e} take $N=DX$, $Q=[1,X]\cap\Z$ and
$T=\lfloor K^{1/3}\rfloor$. With $\E_X$ denoting expectation
over $x$, we get
\begin{equation}\label{vanishtail}
 \limsup_{X\to\infty}\E_X\left(
            (M^{\ge K}(V_r))^2+(\V_q^{\ge K}(V_r))^q\right)
                    \ll K^{-2/3}.
\end{equation}
Only decay is needed. The bound also holds for $R_r$ by the
eventual monotonicity and size of $d_r$. Thus \eqref{truncate}
and the bound for the maximum permit passage to all lengths
in the first limit, by testing with bounded Lipschitz functions.
For convergence of moments use \eqref{allp} with $Q$ containing
$[1,X]$ and of length $\lceil CX\rceil$, and the bounded total
variation of $d_r$. This gives uniform integrability at fixed
$H$ for every finite power. The field assertions on compact
sets only require a fixed window at this stage. Apply the
independent-sign results as $H\to\infty$.

The location, the existence of a tie and the lengths of
all maximisers also transfer at each fixed $H$. Indeed
$[x,x+H)\cap\Z$ has moment at least $c_r/H$ for $r\ge2$ by
\eqref{positive}. Outside the event $M^{\ge K}(V_r)\ge c_r/H$,
which has vanishing upper limiting probability as $K\to\infty$,
every maximiser is determined by the fixed truncation. This
reasoning applies to the independent model as well.

\begin{proof}[Proof of Corollary~\ref{finite}]
For any fixed finite range of endpoints the even $p$th
moments in \eqref{single} and \eqref{diff} converge to
their independent values. Each monomial after cancellation
has even degree at most $pm_r$, and the boundary error
vanishes. Thus for any fixed finite list of dyadic length
ranges the estimates at these grid points hold for all
sufficiently large $X$, with a uniform enlargement of the
constants. We can choose $1/q<\theta<1/2-2/p$. The proof
of Section~\ref{endpoints} up to the end of that list bounds
the limiting upper $L^2$ norm of the two centred functionals
by a constant times $\sum_{j\ge0}(2^j H)^{-D_r/2}$.
The estimate \eqref{local} needs only the even degrees
through $2m_r$, so \eqref{vanishtail} and \eqref{truncate}
permit removal of the list cutoff in $L^2$. Finally the
maximum of $d_r$ is $d_r(H)$ for large $H$ and its variation
is $d_r(H)-d_r(\lfloor CX\rfloor)$, realised along a nested
pair through $x$. Apply the reverse triangle inequalities
for the two functionals.
\end{proof}

\subsection{A simultaneous limit}
Fix a finite list of orders and shift sets. We spell out the
use of \eqref{meso} to avoid interchanging limits. For any
fixed $M_0>1$ take $K=\lfloor H^{M_0}\rfloor$. On intervals
of lengths up to $K_0 K$ in use at $x$ all indices of the
signs are within $O(K)$ of $x$. For polynomials of fixed
degree in these signs with sum of absolute coefficients at
most a fixed power of $H$, their empirical expectations
differ from the independent-sign expectations by $O(H^{-A_1})$
for every fixed $A_1>0$. To see this, discard $O(K)$ boundary
values of $x$ at cost negligible even after multiplication
by any fixed power of $H$, since $\log H=o(\log X)$. Cancel
pairs and translate any remaining shifts. A difference of
two prefix sums as in \eqref{meso}, with $M>M_0$ and $A_0$
sufficiently large, bounds each nonconstant product.
This argument applies also to a sampling range of size $DX$
for fixed $D\ge1$.

Consequently on compact endpoint ranges all joint polynomial
moments in the proof of finite-dimensional convergence agree
in the limit. In order one use the sums \eqref{lin} before
squaring, so that the limit identified by moments is Gaussian.
The grid estimates \eqref{single} and \eqref{diff} hold
uniformly for scales through $K_0K$ in this argument.
Indeed apply the comparison to any fixed even power, and
take $A_1$ large enough to absorb the error at the smallest
nonzero endpoint distance, one lattice step. The estimate
also applies with the two lengths differing by at most a
fixed factor. The continuity and dyadic summation arguments
of Section~\ref{endpoints} therefore apply on the growing
truncation.

For lengths above $K$ take $T=\lfloor K^{1/3}\rfloor$.
The same polynomial comparison gives the bound in
\eqref{local} at this $T$ without a limit, with boundary cost
$O(T/X)$ and an error smaller than any prescribed inverse
power of $H$. Thus the left side in \eqref{vanishtail}
before taking a limit is $O(K^{-2/3})$. By \eqref{allp}
and interpolation, for each fixed $p\ge2$ there is $c_p>0$
such that the empirical $L^p$ cost of the maximum and variation
on this tail is $O(K^{-c_p})$ for both $V_r$ and $R_r$.
For any desired finite collection of moments choose $p$ larger
than their orders, and then choose $M_0$ so large that these
errors tend to zero even after multiplication by $H^{D_r/2}$.
Use \eqref{truncate} also for $V_r$ before subtracting $d_r(H)$
from the two functionals. This comparison with the growing
truncation proves the centred assertions.

For the second term of the original variation on a \emph{finite}
truncation, the proof of \eqref{MV} needs an arrival interval
of negligible value. At length $K_0K$ a fixed interval centred
at $x$ contains all admissible intervals of lengths below $K$.
Its moment multiplied by $H^{D_r/2}$ tends to zero in $L^p$
by the tail estimate. The maximum over intervals of length
at least $K$ is negligible on the same scale. The lower
bound of the variation by the maximum in \eqref{MV} therefore
holds up to a term tending to zero in $L^p$. The arguments
of Section~\ref{largestchange} now apply, with the same
uniform integrability.

For the length estimates on the truncation it suffices to
use \eqref{diff} with an arbitrarily large \emph{fixed}
even $p$. In the range $1\le l\le H$ the cost for any one
comparison is $O_p((H^{r-2}l)^{-p/2})$. Sum this over
$O_B(H^2)$ intervals with $l\ge1$ for $r\ge3$, or
$l\ge H^\eps$ for $r=2$. For lengths from $2H$ up to $K$
the cost of a fluctuation $\gg1/H$ on the reference interval
and on the dyadic ranges is bounded by
\[
  O_p\left(H^{-p(r-1)/2}
       +\sum_{L=2^jH,\ j\ge1} L^2 (H/L^{D_r/2})^p\right).
\]
Above $K$ use \eqref{positive} and the tail probability
bound $O(H^2 K^{-2/3})$ from the empirical form of
\eqref{vanishtail}. Choosing $p$ and $M_0$ large enough
gives every stated inverse power. The argument for convergence
in distribution of the endpoints uses just the compact field
limit and this length control. This finishes
Theorem~\ref{empirical}.

\subsection{What fixed words cannot control}

\begin{proof}[Proof of Proposition~\ref{obstruction}]
For each $j\ge1$ use a cyclic word of period $P_j=2^{j+1}$
in which every sign word of length $j+1$ occurs once.
For completeness, take the directed graph of words of length
$j$ with one edge for each word of length $j+1$, from its
prefix to its suffix of length $j$. It is strongly connected
by appending letters and has two edges entering and two
leaving each vertex. Following unused edges until returning
to the start and splicing further closed walks at visited
vertices gives a circuit through all edges exactly once.
Its successive appended signs give the required word.
Every nonempty product of distinct shifts from
$\{0,\ldots,j\}$ then has cyclic mean zero.

Choose endpoints $0=X_0<X_1<\cdots$ so fast growing that
\begin{equation}\label{fast}
 P_{j+1}=o(X_j),\qquad X_{j-1}P_j=o(X_j),\qquad
                   P_j^2=o(H(X_j)).
\end{equation}
Use the $j$th word periodically on $(X_{j-1},X_j]$. This
sequence satisfies \eqref{normal}. Indeed the newest possibly
incomplete block contributes for a fixed nonconstant product
at most $O(P_j+1)$ in absolute value for large
$j$, allowing for the fixed shifts at the ends. The preceding
complete block obeys the corresponding bound with $j-1$,
and everything earlier has length $X_{j-2}$. These errors
are $o(X)$ when $X_{j-1}<X\le X_j$ by \eqref{fast}.

Fix $r\ge2$ and let $u_j$ be the cyclic cube moment of the
$j$th word with all parameters uniform modulo $P_j$.
Then $u_j\ge1/P_j$. In the expression as an average of squares
with the first $r-1$ increments fixed, setting the first
increment to zero gives the value one. On an interval of
length $L\ge P_j$ inside the periodic part the moment is
\begin{equation}\label{periodic}
                         u_j+O_r(P_j/L).
\end{equation}
Indeed partition the parameter lattice into boxes of side
$P_j$. Each full box has mean $u_j$. The remaining parameters
are within $O_r(P_j)$ of a face of the cube domain and number
$O_r(P_j L^r)$, by fixing a vertex near an endpoint.

At $X=X_j$, $H=H(X_j)$ take
$\delta X\le x\le(1-\delta)X$ for any fixed $0<\delta<1/2$.
The interval $J=[x,x+H)\cap\Z$ lies in the newest block and
has moment $u_j+o(1/P_j)$. Enlarge it to $J'$ of length $X$
with the same right end. The part at nonpositive integers is
zero. Removing the earlier blocks changes the moment by
$O_r(X_{j-1}/X)$ by counting a vertex there. If $L$ is the
remaining length, the new moment is
\[
           \frac{p_r(L)}{p_r(X)}\big(u_j+O_r(P_j/L)\big),
                    \qquad L=x+H-1-X_{j-1}.
\]
Thus $L/X\le1-\delta/2$ for large $j$. The drop on this
single enlargement is at least $c_{r,\delta}/P_j$ by
\eqref{fast}, \eqref{asym} and \eqref{periodic}. Multiplying
by $H$ and then letting $\delta\downarrow0$ proves the claim.
\end{proof}

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) was used for mathematical exploration,
proofs, drafting, internal review, literature comparisons and
the implementation of finite checks. The proof does not depend
on the computations. They compare finite counts obtained from
binary polynomials, cumulants and exhaustive averages of small
sign words. The theorems of this paper have not been formally
verified. No independent human review is claimed.

\end{document}